\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=28mm,bottom=29mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{21,65,93}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A maximal ideal of infinite height in a Noetherian domain with the descending chain condition on prime ideals},pdfauthor={Riki Kase},pdfsubject={Noncommutative ring theory}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\textit{A maximal ideal of infinite height}\hfil Riki Kase\quad\thepage}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}\vspace{10pt}%
    {\large\@author\par}\vspace{10pt}%
  \endgroup}
\makeatother
\title{A maximal ideal of infinite height in a\\Noetherian domain with the descending\\chain condition on prime ideals}
\author{Riki Kase}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a left and right Noetherian domain in which every descending
chain of two-sided prime ideals stabilizes, yet one maximal ideal has
infinite height. All prime ideals are completely prime, and every other
prime has finite height. The construction starts with a commutative
Noetherian domain whose variables occur in finite blocks of unbounded
size. In a skew polynomial ring over this domain we take the idealizer of
the right ideal generated by $X-1$. Finite-dimensionality of the fixed
spaces in cyclic modules gives both Noetherian conditions. We describe the prime
spectrum as an ordered set and compute the individual heights. In
particular, the primes strictly below the exceptional maximal ideal
form a union of finite Boolean lattices sharing only their least
element. This separates part (b) of Test Problem 3 of Goodearl and
Warfield from the conjunction of parts (a) and (c).
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}

How long can a chain of prime ideals ending at a prescribed prime be?
The descending chain condition (DCC) rules out an infinite strict descent
from that prime. A finite bound on the lengths of all such descents is a
stronger requirement. In a commutative Noetherian ring the latter bound
always exists. Indeed, Krull's height theorem bounds the height of a prime
by the number of elements in any finite generating set for it
\cite[Tag 0BBZ]{Stacks}. We show that the two conditions differ even for
left and right Noetherian domains in which every prime factor is a domain.

All rings have an identity. A domain is a nonzero ring without zero
divisors. We write $\operatorname{Spec} A$ for the set of proper two-sided
prime ideals of a ring $A$, ordered by inclusion. Thus $Q$ is prime if
\[
        aAb\subseteq Q \quad\Longrightarrow\quad a\in Q
                 \ \text{or}\ b\in Q .
\]
This agrees with the definition using products of two-sided ideals.
Apply the product criterion to $AaA$ and $AbA$ for one implication.
Conversely, if $IJ\subseteq Q$ and $a\in I\setminus Q$, then
$aAb\subseteq Q$ for every $b\in J$, so $J\subseteq Q$.
A proper two-sided ideal $Q$ is \emph{completely prime} if $A/Q$ is a
domain. We define $\operatorname{ht}_A Q$ as the supremum in
$\mathbb{N}\cup\{\infty\}$ of the lengths of finite chains of primes
ending at $Q$, counting strict inclusions. All heights here refer to this
order on two-sided primes. The module Krull dimensions will enter only through a lower bound.

\begin{theorem}\label{thm:main}
There exist a field $k$ of characteristic zero, a left and right
Noetherian $k$-algebra $R$ which is a domain, and a surjection
$\varepsilon\colon R\to k$ with kernel $P$ having the following
properties.
\begin{enumerate}
\item For every $n\geq 0$ there is a chain of completely prime ideals
\[
  0=Q_{n,0}\subsetneq\cdots\subsetneq Q_{n,n}\subsetneq P
\]
of length $n+1$. Thus the fixed maximal ideal $P$ has infinite height.
\item Every prime of $R$ is completely prime. Each prime other than $P$
has finite height.
\item The prime ideals of $R$ satisfy DCC, and every nonzero prime
contains a prime of height one.
\end{enumerate}
\end{theorem}

Test Problem~3 of Goodearl and Warfield \cite[Appendix, p.~320]{GW}
asks whether a Noetherian ring satisfies (a) DCC on prime ideals,
(b) finiteness of every prime height, and (c) the condition that each
nonminimal prime contains a prime of height one. Theorem~\ref{thm:main} shows
that (a) and (c) together do not imply (b). For background on (a)
see \cite[p.~1101]{MM}. The use of DCC to obtain
height-one primes occurs, for example, in the work of Bell, Rogalski
and Sierra \cite[\S 2]{BRS}. Theorem~\ref{thm:main} shows that even
when both properties hold, a single prime can admit descents of
arbitrarily large finite length. The companion paper \cite{Chain}
constructs a different Noetherian domain in which the nonzero proper
two-sided ideals form a strictly descending sequence of completely prime
ideals and there are no primes of height one. The two constructions
are independent.

The starting point is Nagata's example of a commutative Noetherian ring
of infinite dimension \cite[Appendix, Example~1]{Nagata}, in the form of
a localization at the complement of a union of coordinate primes
\cite[Tag 02JC]{Stacks}. In that construction the long chains end at
different maximal ideals. We take a skew polynomial ring $T=H[X;\sigma]$
over such a localization $H$. Each coordinate prime gives a prime of
$T$ by extension. When we contract these primes to
\[
                    R=k+(X-1)T,
\]
they all lie strictly below $P=(X-1)T$, and the chains retain their
lengths. The reason is a degree calculation that continues to hold
after any of the coordinate specializations.

The main finiteness issue is the passage from $T$ to $R$. The subring
$R$ is the idealizer of the right ideal $P$ in $T$
(Proposition~\ref{prop:idealizer}). For general
Noetherian criteria for idealizers see Rogalski
\cite[Propositions 2.1 and 2.2]{Rog}, with sides interchanged for a
right ideal. Our choice of a subring of the form $k+I$ was motivated
by Fang and Bell \cite[Lemma~2.1]{FB}, who study this construction in a
local ring. Here $T$ has a quotient $H$ with many maximal ideals.
We give a direct argument on both sides. We choose $\sigma$ to give
distinct eigenvalues to distinct monomials. This controls the vectors
fixed by $X$ in every cyclic $T$-module and also lets us separate
coefficients in prime ideals.

Sections~\ref{sec:blocks} and \ref{sec:fixed} give the construction and
the fixed space argument. Section~\ref{sec:chains} proves the
Noetherian conditions and constructs the long chains.
Section~\ref{sec:bound} treats all ordinary prime ideals and completes
the proof of the theorem. Theorem~\ref{thm:classification} in
Section~\ref{sec:classification} determines the order on the spectrum
and the exact heights.

\section{The coefficient ring and the skew extension}\label{sec:blocks}

For $n\geq 1$ set $E_n=\{(n,i)\mid 0\leq i<n\}$ and put
\[
 E=\bigcup_{n\geq 1} E_n,\qquad
 k=\mathbb{Q}(u_e\mid e\in E),\qquad B=k[Y_e\mid e\in E].
\]
The $u_e$ are algebraically independent over $\mathbb{Q}$, and the
$Y_e$ are commuting indeterminates over $k$. We write $Y_{n,i}$ for
$Y_{(n,i)}$. Let $\pi_n$ be the endomorphism of $B$ that sets the
variables of $E_n$ equal to zero and fixes all other variables and $k$.
Set
\[
    S=\{f\in B\mid \pi_n(f)\ne 0\ \text{for all }n\geq 1\},
    \qquad H=S^{-1}B.
\]
The set $S$ is multiplicatively closed and excludes zero. In
particular, $H$ is a domain and we regard $B$ as a subring of $H$.

\begin{lemma}\label{lem:noethH}
The ring $H$ is Noetherian.
\end{lemma}

\begin{proof}
Consider an ascending chain of ideals of $H$ with a nonzero term.
Clearing a denominator and discarding earlier terms, we can fix a
nonzero $f\in B$ in every term of the chain. Choose $d$ so that the
variables occurring in $f$ belong to blocks with index less than $d$.
Let $U$ be the polynomial ring over $k$ on all the variables of
blocks with index at least $d$.

For each $0\ne q\in U$, first choose $r\ge d$ so that no variable
from the entire block $E_r$ occurs in $q$. Such a block exists since
$q$ involves only finitely many variables. Now take any variable $Y$
of $E_r$. In particular $\pi_r(q)=q$. We claim that
\begin{equation}\label{eq:unit}
                         q+fY\in S .
\end{equation}
If $\pi_n(q+fY)=0$, applying $\pi_r$ and using commutativity of the
two substitutions gives $\pi_n(q)=0$. This forces $n\geq d$ and
$n\ne r$. But then $\pi_n(fY)=fY\ne 0$, a contradiction.

For each ideal $I$ in the chain, $qx\in I$ with $x\in B$ gives
$(q+fY)x\in I$, hence $x\in I$ by \eqref{eq:unit}. Thus $I\cap B$
is saturated with respect to $U\setminus\{0\}$. The ring
\[
 (U\setminus\{0\})^{-1}B
   =\operatorname{Frac}(U)[Y_{n,i}\mid n<d,\ 0\leq i<n]
\]
is Noetherian by the Hilbert basis theorem. The extensions of the
contractions $I\cap B$ therefore stabilize in this ring. Saturation
recovers each contraction, and extension to $H$ recovers each $I$.
\end{proof}

For $F\subseteq E_n$ write
\[
              \mathfrak a_F=(Y_e\mid e\in F)H .
\]
We allow $F=\varnothing$, giving $\mathfrak a_\varnothing=0$.

\begin{lemma}\label{lem:coords}
Each $\mathfrak a_F$ is prime, and $Y_e\in\mathfrak a_F$ exactly when
$e\in F$. For every $n$, the ideal $\mathfrak a_{E_n}$ is maximal.
If $e$ and $e'$ belong to different blocks, $Y_e+Y_{e'}$ is a unit
of $H$.
\end{lemma}

\begin{proof}
In $B$ the ideal generated by the indicated variables is the kernel of
the substitution setting them equal to zero. The image is a polynomial
ring on the remaining variables. The kernel misses $S$, since setting
the rest of the $n$th block equal to zero gives $\pi_n$. Localization
now gives both primeness and the assertion about individual variables.

For $F=E_n$, every nonzero polynomial $q$ in the remaining variables
is the image of an element of $S$. Indeed, choose a variable $Y$ of
$E_n$. The polynomial $q+Y$ survives deletion of block $n$, and after
deletion of any other block the term $Y$ survives without cancellation.
Thus the quotient $H/\mathfrak a_{E_n}$ is a field. Finally,
$Y_e+Y_{e'}$ belongs to $S$ whenever the indices lie in distinct blocks.
\end{proof}

Define the $k$-automorphism $\sigma$ of $B$ by $\sigma(Y_e)=u_eY_e$.
Both $\sigma$ and its inverse commute with the substitutions $\pi_n$,
so they extend to $H$ and preserve every $\mathfrak a_F$. For a
finitely supported family $a=(a_e)_{e\in E}$ of nonnegative integers,
write
\[
      Y^a=\prod_e Y_e^{a_e},\qquad
      \lambda_a=\prod_e u_e^{a_e},\qquad
      \sigma(Y^a)=\lambda_aY^a .
\]
The $\lambda_a$ are pairwise distinct and nonzero. The same holds for
their inverses.

Let $T=H[X;\sigma]$, with coefficients written on the left, so that
$Xh=\sigma(h)X$ for $h\in H$. Define
\begin{equation}\label{eq:R}
      w=X-1,\qquad P=wT,\qquad R=k+P .
\end{equation}
The field $k$ is central in $T$, and $P$ is a right ideal of $T$.
Consequently $R$ is a unital subring of $T$ and $P$ is a two-sided
ideal of $R$. The product of nonzero polynomials of degrees $m,n$
with leading coefficients $a,b$ has leading coefficient
$a\sigma^m(b)\ne 0$ in degree $m+n$. Thus $T$ and $R$ are domains.
In particular, every nonzero element of $P$ has positive degree.
We have $R=k\oplus P$ as vector spaces, and
\begin{equation}\label{eq:eps}
       \varepsilon\colon R\longrightarrow k,\qquad c+wt\longmapsto c
\end{equation}
is a surjective homomorphism. Its kernel $P$ is maximal even as a
left or right ideal of $R$.

\begin{lemma}\label{lem:noethT}
The ring $T$ is left and right Noetherian.
\end{lemma}

\begin{proof}
For a left ideal $L$ of $T$ let $D_m(L)$ be the image under
$\sigma^{-m}$ of the set of coefficients of $X^m$ in the elements of
$L$ of degree at most $m$, including zero. This is an ideal of $H$.
Multiplication on the left by $X$ gives $D_m(L)\subseteq D_{m+1}(L)$.
These ideals stabilize, say at $m=d$. For each $0\leq m\leq d$ choose
a finite set of polynomials of degree at most $m$ in $L$ realizing a
set of generators of $D_m(L)$ by this rule.

The chosen polynomials generate $L$ on the left. In degree $r>d$,
multiply the polynomials chosen at $d$ on the left by $X^{r-d}$.
Their coefficients in degree $r$, after applying $\sigma^{-r}$,
generate $D_r(L)$. For $r\leq d$ use the polynomials chosen at $r$.
In either case applying $\sigma^r$ back shows that an $H$-linear
combination cancels the leading term of any element of $L$ of
degree $r$. Induction on degree finishes the proof on the left.
The opposite ring is isomorphic to $H[X;\sigma^{-1}]$ via the same
generators, so the argument gives the assertion on the right as well.
\end{proof}

\section{Fixed spaces in cyclic modules}\label{sec:fixed}

We first record a substitute for the assertion that the only
$\sigma$-invariants are scalars. We need it modulo ideals that can
have zero divisors in their quotients.

\begin{lemma}\label{lem:fixed}
Let $\tau$ be either $\sigma$ or $\sigma^{-1}$ and let $I$ be a proper
ideal of $H$ with $\tau(I)\subseteq I$. If $a\in H$ satisfies
$\tau(a)-a\in I$, there are $b\in H\setminus I$ and $c\in k$ with
$b(a-c)\in I$.
\end{lemma}

\begin{proof}
Write $qa=f$ with $q\in S$ and $f\in B$. If $q_\alpha,f_\alpha\in k$
are their monomial coefficients, then
\[
              \sum_\alpha(q_\alpha a-f_\alpha)Y^\alpha=0 .
\]
In $H/I$ each summand is either zero or an eigenvector of the induced
$k$-linear endomorphism $\tau$, with eigenvalue $\lambda_\alpha$ or
$\lambda_\alpha^{-1}$ according to the choice of $\tau$. The eigenvalues
are distinct as $\alpha$ varies. To isolate any summand, apply the
product of $\tau-\mu$ over the eigenvalues $\mu$ of the other terms.
This gives a nonzero scalar times the selected summand, so every summand
lies in $I$. Since $q$ is a unit, some $b=q_\alpha Y^\alpha$ lies
outside $I$. Take $c=f_\alpha/q_\alpha$.
\end{proof}

For $I=0$ this gives $H^\sigma=k$, since $H$ is a domain. In particular
we can identify the idealizer in \eqref{eq:R} explicitly.

\begin{proposition}\label{prop:idealizer}
We have $R=\{t\in T\mid tP\subseteq P\}$.
\end{proposition}

\begin{proof}
Each coset in $T/P$ has a unique representative in $H$.
Indeed, $hX=X\sigma^{-1}(h)$ is congruent to $\sigma^{-1}(h)$
modulo $P$, which reduces degree successively, and $H\cap P=0$.
Write $t=h+p$ with $h\in H$ and $p\in P$. The condition $tP\subseteq P$
amounts to $tw\in P$. Since $pw\in P$ and
$hw\equiv\sigma^{-1}(h)-h$ modulo $P$, the condition holds exactly
when $h\in k$.
\end{proof}

\begin{lemma}\label{lem:kernel}
If $U$ is a left ideal of $T$, the space
$\{v\in T/U\mid wv=0\}$ is finite-dimensional over $k$. If $V$ is
a right ideal of $T$, the space $\{v\in T/V\mid vw=0\}$ is likewise
finite-dimensional.
\end{lemma}

\begin{proof}
Suppose the left assertion fails. By Lemma~\ref{lem:noethT} we may
choose a left ideal $U$ maximal among the counterexamples. In
$M=T/U$ put
\[
                       Z=\{v\in M\mid Xv=v\}.
\]
We use $Z$ only as a $k$-vector space. Among all $0\ne v\in Z$ choose
one for which $I=\operatorname{ann}_H(v)$ is maximal, using
Lemma~\ref{lem:noethH}. For $h\in I$ we have
$0=Xhv=\sigma(h)v$, whence $\sigma(I)\subseteq I$.

Since $Xv=v$, the submodule $Tv$ equals $Hv$. We claim
\begin{equation}\label{eq:one}
                           Z\cap Tv=kv .
\end{equation}
If $av\in Z$ with $a\in H$, then $(\sigma(a)-a)v=0$.
Lemma~\ref{lem:fixed} supplies $b\notin I$ and $c\in k$ such that
$b(a-c)v=0$. Now $(a-c)v$ belongs to $Z$, and its $H$-annihilator
contains $I+Hb$ because $H$ is commutative. Maximality forces
$(a-c)v=0$, proving \eqref{eq:one}.

The inverse image of $Tv$ in $T$ strictly contains $U$. Thus the
fixed space of $X$ in $M/Tv$ is finite-dimensional by the choice of
$U$. The projection from $M$ maps $Z$ into that space with kernel
$kv$, a contradiction. For the right assertion use the left assertion
in $T^{\mathrm{op}}\simeq H[X;\sigma^{-1}]$. The element $w$ corresponds
to $X-1$, and Lemma~\ref{lem:fixed} applies to $\sigma^{-1}$.
\end{proof}

\begin{remark}
The two fixed spaces express the two finiteness conditions that arise
for an idealizer. On the right, evaluation at $1+P$ identifies
$\operatorname{Hom}_T(T/P,T/V)$ for right modules with the kernel of
right multiplication by $w$ on $T/V$. On the left, multiplication by
$w$ identifies the kernel on $T/U$ with $(P\cap U)/PU$. Indeed
$PU=wU$, and $w$ is left cancellable in $T$. We give the chain
arguments below to make explicit how each space enters the proof.
\end{remark}

\section{Noetherianity and long chains below one maximal ideal}
\label{sec:chains}

\begin{proposition}\label{prop:noethR}
The ring $R$ is right and left Noetherian.
\end{proposition}

\begin{proof}
Products of additive subgroups denote finite sums of products.
For an ascending chain of right ideals $V_i$ of $R$, the right
ideals $V_iwT$ of $T$ stabilize at some $L$. On this tail we have
\[
                       V_iw\subseteq L\subseteq V_i
\]
since $wT\subseteq R$. Thus the $V_i/L$ form an ascending chain of
$k$-subspaces in the kernel of right multiplication by $w$ on $T/L$.
Lemma~\ref{lem:kernel} proves stabilization.

For an ascending chain of left ideals $U_i$ of $R$, pass to a tail
on which $TU_i$ is a fixed left ideal $L$ of $T$. Set
\[
                  W_i=\{t\in T\mid wt\in U_i\}.
\]
These are $k$-subspaces. The inclusion $wTU_i\subseteq U_i$ gives
$L\subseteq W_i$, while $wW_i\subseteq U_i\subseteq L$.
Consequently $W_i/L$ lies in the kernel of left multiplication by
$w$ on $T/L$. By Lemma~\ref{lem:kernel} the $W_i$ stabilize, and so do
the intersections $U_i\cap P=wW_i$. The images of $U_i$ in $R/P=k$
also stabilize. Once both are constant, each element of $U_{i+1}$
has the same image as some element of $U_i$ and their difference
lies in $U_{i+1}\cap P=U_i\cap P$. Hence $U_{i+1}=U_i$.
\end{proof}

For $F$ contained in a single block, define
\[
                       C_F=R\cap\mathfrak a_F T .
\]

\begin{proposition}\label{prop:long}
Each $C_F$ is completely prime and lies strictly below $P$. For
$F\subsetneq G$ in one block we have $C_F\subsetneq C_G$.
\end{proposition}

\begin{proof}
Since $\sigma(\mathfrak a_F)=\mathfrak a_F$, the ideal
$\mathfrak a_F T$ is two-sided, and coefficient reduction gives
\[
            T/\mathfrak a_F T
             \simeq (H/\mathfrak a_F)[X;\bar\sigma] .
\]
This is a domain by Lemma~\ref{lem:coords} and the leading coefficient
calculation. Its subring $R/C_F$ is therefore a domain. If $c+wt$
with $c\in k$ maps to zero in this quotient, then $c=0$, since every
nonzero right multiple of $X-1$ still has positive degree. Also $w$
survives in the quotient. Hence $C_F\subsetneq P$. For $e\in G\setminus F$
the element $wY_e$ belongs to $C_G$ and its image modulo
$\mathfrak a_F T$ is nonzero. This proves strictness.
\end{proof}

For $n\geq 1$ and $0\leq j\leq n$, take
$F_{n,j}=\{(n,i)\mid 0\leq i<j\}$ and $Q_{n,j}=C_{F_{n,j}}$.
Proposition~\ref{prop:long} gives the chain of Theorem~\ref{thm:main}
since $C_\varnothing=0$. For $n=0$ use $0\subsetneq P$.
In particular, $P$ is independent of the choice of chain.

\section{A finite bound at every other prime}\label{sec:bound}

The long chains were obtained by contracting completely prime ideals.
To prove DCC we must account for \emph{all} prime ideals of $R$. We
first pass from $R$ to $T$ by an order embedding whose proof uses
only ordinary primeness.

\begin{lemma}\label{lem:bridge}
For $Q\in\operatorname{Spec} R$ with $Q\ne P$, put
\begin{equation}\label{eq:bridge}
 J_Q=\{a\in T\mid wsat\in Q\ \text{for all }s,t\in T\}.
\end{equation}
Then $J_Q$ is a prime ideal of $T$, and
\begin{equation}\label{eq:recover}
      J_Q\cap R\subseteq Q=\{q\in R\mid qP\subseteq J_Q\}.
\end{equation}
In particular the map $Q\mapsto J_Q$ preserves and reflects inclusion.
\end{lemma}

\begin{proof}
By maximality of $P$ we may fix $p\in P\setminus Q$. The set $J_Q$
is a two-sided ideal by its definition, and $p\in wT$ shows that
$1\notin J_Q$. For $a,b\notin J_Q$, choose $s,t,u,v\in T$ with
$wsat,wubv\notin Q$. These two elements belong to $R$, so there is
$r\in R$ such that
\[
              (wsat)r(wubv)=ws\bigl(a(trwu)b\bigr)v\notin Q .
\]
Thus $aTb\not\subseteq J_Q$.

For $q\in J_Q\cap R$, we have $pRq\subseteq Q$, so $q\in Q$.
If $q\in Q$, then $(ws)q(wut)\in Q$ for every $s,u,t\in T$,
giving $qP\subseteq J_Q$. Conversely, $q\in R$ and $qP\subseteq J_Q$
imply $qRp\subseteq J_Q\cap R\subseteq Q$, hence $q\in Q$.
This proves \eqref{eq:recover}. The definition gives preservation of
inclusions, and \eqref{eq:recover} gives reflection.
\end{proof}

\begin{lemma}\label{lem:contract}
Let $J\in\operatorname{Spec} T$ and put $\mathfrak a=J\cap H$.
Then $\mathfrak a$ is a prime ideal of $H$, and
\begin{equation}\label{eq:cases}
  J=
  \begin{cases}
     \{f\in T\mid f(0)\in\mathfrak a\} & \text{if } X\in J,\\
     \mathfrak a T & \text{if } X\notin J .
  \end{cases}
\end{equation}
Here $f(0)$ denotes the constant coefficient. In both cases $J$ is
completely prime.
\end{lemma}

\begin{proof}
If $X\in J$, the assertions follow from $T/XT\simeq H$. Suppose
$X\notin J$. Recall that a nonzero normal element $z$ of a prime
ring $A$ is regular on both sides. Indeed, $zb=0$ gives
$zAb=Azb=0$, so $b=0$, and $bz=0$ similarly gives $bAz=0$.
The elements $X$ and $Y_e$ are normal in $T$ by the automorphism
relation and $XY_e=u_eY_eX$, and their images remain normal in $T/J$.
Hence $X$ can be cancelled modulo $J$. From $Xh=\sigma(h)X$ and
$hX=X\sigma^{-1}(h)$ we obtain $\sigma(\mathfrak a)=\mathfrak a$.

By Lemma~\ref{lem:coords}, there is an $e$ with $Y_e\notin J$.
If $f=\sum_i a_iX^i\in J$, then for every $m\geq 0$ we have
\[
     fY_e-u_e^mY_ef
        = Y_e\sum_i (u_e^i-u_e^m)a_iX^i\in J .
\]
After cancelling $Y_e$, the sum still belongs to $J$. Fix an index
$i$ in the support of $f$ and repeat this operation for all other
indices $m$ in that support. The surviving term is $a_iX^i$ multiplied
by a nonzero scalar, since the powers of $u_e$ are distinct. Cancelling
$X^i$ gives $a_i\in\mathfrak a$. This proves $J=\mathfrak a T$.

We still have to show that $\mathfrak a$ is prime. Every polynomial
in $B\cap\mathfrak a$ has all its monomials in $\mathfrak a$ by
eigenvalue separation for $\sigma$ on $H/\mathfrak a$, as in
Lemma~\ref{lem:fixed}. Take $x,y\in H\setminus\mathfrak a$, clear
their denominators, and discard from the two numerators all terms
in $\mathfrak a$. The remaining polynomials $f,g\in B$ are nonzero.
Their product is nonzero in $B$. Choose any monomial having nonzero
coefficient in $fg$ after collecting terms. It is a product of
monomials from $f$ and $g$ whose images in $T/J$ are nonzero and
normal. Their product is nonzero by regularity. Hence $fg$ has a
monomial outside $\mathfrak a$, and eigenvalue separation gives
$fg\notin\mathfrak a$. It follows that $xy\notin\mathfrak a$.

Finally $T/J\simeq (H/\mathfrak a)[X;\bar\sigma]$ is a domain.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:noethH} and the commutative height theorem
\cite[Tag 0BBZ]{Stacks}, every prime of $H$ has finite height.
For $J\in\operatorname{Spec}T$ define
\begin{equation}\label{eq:rank}
      r(J)=\operatorname{ht}_H(J\cap H)+\mathbf 1_{\{X\in J\}} .
\end{equation}
This natural number increases strictly under strict inclusion of
primes. Indeed, if membership of $X$ is unchanged, the contractions
must increase strictly by \eqref{eq:cases}. If membership changes, the
second term increases while the first cannot decrease.

Fix $Q\in\operatorname{Spec}R$ with $Q\ne P$. No prime below or equal
to $Q$ can be $P$, by maximality. Lemma~\ref{lem:bridge} sends any
chain ending at $Q$ to a chain of the same length ending at $J_Q$.
Thus
\[
                \operatorname{ht}_R Q\leq r(J_Q)<\infty .
\]
Also, if $ab\in Q$ with $a\notin Q$, then $a\notin J_Q$ and
$abP\subseteq J_Q$ by \eqref{eq:recover}. Complete primeness of $J_Q$
gives $bP\subseteq J_Q$, hence $b\in Q$. The remaining prime $P$ is
completely prime by \eqref{eq:eps}.

An infinite strictly descending chain would have a tail starting at a
prime different from $P$, contradicting the finite height just proved.
By DCC, below any nonzero prime, allowing equality, there exists a prime
minimal among the nonzero ones. It has height one because $0$ is prime.
Together with Propositions~\ref{prop:noethR} and \ref{prop:long}, this
proves the theorem.
\end{proof}

\section{The ordered spectrum and exact heights}\label{sec:classification}

We now determine the image of the embedding in Lemma~\ref{lem:bridge}.
For each $\mathfrak p\in\operatorname{Spec} H$ set
\[
       D_{\mathfrak p}=\{f\in R\mid f(0)\in\mathfrak p\}.
\]
The constant coefficient map on $T$ restricts to a surjection
$R\to H$, since $-wh$ has constant coefficient $h$ for $h\in H$.
Thus $R$ is not finitely generated over $k$, as the fraction field
of $H$ has infinite transcendence degree over $k$. The restricted map differs from $\varepsilon$, since $X=1+w$ lies in $R$
and has $\varepsilon(X)=1$.

\begin{theorem}\label{thm:classification}
Contraction is an order isomorphism from $\operatorname{Spec}T$ onto
$\operatorname{Spec}R\setminus\{P\}$ with inverse $Q\mapsto J_Q$.
Apart from $P$, the distinct primes of $R$ are exactly
\[
    C_F\quad(F\subseteq E_n\text{ for some }n\geq 1),
       \qquad D_{\mathfrak p}\quad
                (\mathfrak p\in\operatorname{Spec}H),
\]
where the empty set indexes only one prime. The inclusions within and
between these families are given by
\begin{align*}
 C_F\subseteq C_G &\ \Longleftrightarrow\ F\subseteq G,\\
 D_{\mathfrak p}\subseteq D_{\mathfrak q}
          &\ \Longleftrightarrow\ \mathfrak p\subseteq\mathfrak q,\\
 C_F\subseteq D_{\mathfrak p}
          &\ \Longleftrightarrow\ \mathfrak a_F\subseteq\mathfrak p .
\end{align*}
Every $C_F$ lies strictly below $P$. Each $D_{\mathfrak p}$ is
incomparable with $P$ and is contained in no $C_F$. The heights are
\[
 \operatorname{ht}_R C_F=|F|,\qquad
 \operatorname{ht}_R D_{\mathfrak p}=\operatorname{ht}_H\mathfrak p+1 .
\]
\end{theorem}

\begin{proof}
No proper two-sided ideal of $T$ contains $w$. In fact,
\[
                  wY_e-u_eY_ew=(u_e-1)Y_e
\]
would force every $Y_e$ into such an ideal, contrary to
Lemma~\ref{lem:coords}. By Lemma~\ref{lem:contract} every prime $J$
of $T$ is completely prime. Thus $J\cap R$ is completely prime and
differs from $P$. We have $J\subseteq J_{J\cap R}$ by
\eqref{eq:bridge}. For the reverse inclusion take $s=t=1$ in that
formula. Then $wa\in J$ forces $a\in J$. Conversely, for $Q\ne P$
and $q\in Q$, \eqref{eq:recover} gives $qw\in J_Q$, hence $q\in J_Q$.
Thus $J_Q\cap R=Q$. This proves the order isomorphism.

To refine the second case of \eqref{eq:cases}, take $J$ avoiding $X$
and put $F=\{e\in E\mid Y_e\in J\}$. By Lemma~\ref{lem:coords} the
set $F$ lies in a single block if it is nonempty. For $h\in J\cap H$,
clear its denominator. Each monomial in the numerator lies in $J$
by the eigenvalue argument in Lemma~\ref{lem:contract}. Such a
monomial must have a factor $Y_e$ with $e\in F$ by complete primeness.
It follows that $J\cap H=\mathfrak a_F$. Conversely, all the ideals
$\mathfrak a_F T$ are prime by the quotient calculation in
Proposition~\ref{prop:long}. The primes containing $X$ are precisely
the inverse images of the primes of $H$ under the constant coefficient
map.

Comparing these two lists in $T$ gives the three inclusion criteria
by the order isomorphism. In particular, for the third criterion the
constant coefficients of the elements of $\mathfrak a_F T$ form
exactly $\mathfrak a_F$. Every $D_{\mathfrak p}$ contains $X$, whereas
$P$ and all $C_F$ omit $X$. Proposition~\ref{prop:long} and maximality
of $P$ give the remaining comparisons.

The primes below or equal to $C_F$ correspond to all subsets of $F$,
so its height is $|F|$. For $D_{\mathfrak p}$ the bound
\eqref{eq:rank} gives at most $\operatorname{ht}_H\mathfrak p+1$.
Choose a chain in $H$ ending at $\mathfrak p$ of maximum length,
which exists since its height is finite. Replace every term
$\mathfrak q$ by $D_{\mathfrak q}$ and prepend $0$. This adds one
strict inclusion since even $D_{(0)}$ contains $X$.
\end{proof}

\begin{corollary}
The height-one primes are $XT\cap R=D_{(0)}$ and the ideals
$C_{\{e\}}$ for $e\in E$. For every $n\geq 1$ the chain from $0$
to $P$ constructed in Section~\ref{sec:chains} is saturated.
\end{corollary}

\begin{proof}
The height formulas give the first assertion since $H$ is a domain.
The primes strictly below $P$ are precisely the $C_F$. Successive
initial subsets of $E_n$ differ by one element, and $E_n$ is maximal
among subsets contained in a single block.
\end{proof}

Thus a strict descent from $P$ chooses a finite set $F$ at its first
step, after which at most $|F|$ further steps are possible. Taking
larger blocks increases this bound without producing an infinite
descent.

\begin{corollary}
Both regular modules have Krull dimension at least $\omega$.
\end{corollary}
\begin{proof}
For completely prime ideals $J\subsetneq I$ choose $a\in I\setminus J$.
In the left regular module of $R/J$, the descending chain of left
ideals generated by the powers of $\bar a$ has each successive factor
isomorphic to $R/(J+Ra)$, by right cancellation in $R/J$.
Each factor therefore maps onto $R/I$. By the successive-quotient
definition, a finite dimension bound $d$ for $R/J$ gives a strictly
smaller bound for $R/I$. The chains of Theorem~\ref{thm:main}
exclude every finite bound for $R$. Apply the same argument to the
opposite ring. Existence of the ordinal dimensions follows from
Noetherianity \cite[Chapter~15]{GW}. Alternatively,
\cite[Exercise~15F]{GW} gives both lower bounds by comparison with
classical Krull dimension.
\end{proof}

\paragraph{Scope of formal verification.}
The Lean 4 theorem \texttt{RingResearch.problem4b\_separation} in
\texttt{NHFinal.lean} formalizes the existence assertion of
Theorem~\ref{thm:main} with a surjection onto a field. It includes
the unbounded chains at one prime, finite height at every other
ordinary prime, complete primeness of all primes, DCC and the
height-one assertion. The characteristic of the field is explicit
in our construction. The idealizer identification and the order
isomorphism, exact heights and module dimension bounds here are separate
arguments in this paper.

The formal statements described above were checked locally using Lean 4.36.0 and Mathlib revision
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}}.

\paragraph{Use of AI.}
Riki Kase selected the research questions and directed the investigation.
OpenAI's ChatGPT and Codex were used to develop the construction and
proofs, to prepare and check the Lean formalization, and to write the
English manuscript.

\end{document}